\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amssymb,microtype,booktabs}
\usepackage[letterpaper,margin=0.96in,headheight=14pt]{geometry}
\usepackage[hidelinks,bookmarks=false]{hyperref}
\hypersetup{pdfproducer={},pdfcreator={},pdftitle={},pdfauthor={},pdfsubject={},pdfkeywords={}}
\usepackage{iftex}
\ifPDFTeX
  \pdfinfoomitdate=1 \pdftrailerid{} \pdfsuppressptexinfo=-1
\fi
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\title[Balanced triangle colorings]{The Erd\H{o}s--Gy\'arf\'as Balanced Triangle Number Is 17}
\author{C. M. Hong}\address{Orchestration AI, Inc.}\date{30 December 2026. \quad DOI: \href{https://doi.org/10.5281/zenodo.25787808}{10.5281/zenodo.25787808}}
\begin{document}
\begin{abstract}
In 1999 Erd\H{o}s and Gy\'arf\'as proved $13\le g_2(3)\le17$, where $g_2(3)$ is the least order of a red--blue complete graph in which every half of the vertices, rounded up, contains a triangle of each color. We prove that $g_2(3)=17$. An extension by two vertices reduces the lower bound to order 15. A monochromatic four-clique forces the remaining eleven vertices into a family of 6,119,604 graphs. An exhaustive search shows that none of them extends to order 15. The complete search program is printed in the appendix. A cyclic construction gives $g_2(k)\le4(k-1)^2+1$ for all $k\ge2$.
\end{abstract}
\maketitle

\section{The finite problem}
For a positive integer $N$, call a red--blue coloring of the edges of $K_N$ \emph{balanced for $k$} if each $\lceil N/2\rceil$-set contains both a red and a blue $K_k$. Write $g_2(k)$ for the least such $N$. In the notation of Erd\H{o}s and Gy\'arf\'as \cite[p.~80]{EG}, this is a balanced $(2,k)$-coloring. Their Proposition~4 on p.~86 gives
\[
                    13\le g_2(3)\le17.
\]
We determine the exact value.

\begin{theorem}\label{main}
The minimum order of a balanced triangle coloring is $g_2(3)=17$.
\end{theorem}

Equivalently, for every graph on 15 vertices, either the graph or its complement has an induced triangle-free subgraph on eight vertices. The equivalence with the lower bound follows from Lemma~\ref{grow}. The question here fixes two colors and requires cliques of order three. The balanced coloring conjecture in \cite[Section~4]{EG} varies the number of colors and requires an \emph{edge} of each color.

Our proof uses neither bound from \cite{EG}. We construct a coloring at order 17 and exclude smaller orders by the search in Appendix~A.

\begin{lemma}\label{grow}
If a balanced triangle coloring exists at any positive order below 17, one exists at order 15.
\end{lemma}
\begin{proof}
At even order $2m$, delete one vertex. The tested size remains $m$. At odd order $2m+1$, add vertices $u,v$, color every edge from $u$ to the original vertices red and every edge from $v$ to them blue. Color $uv$ arbitrarily.

Consider $m+2$ vertices of the enlarged graph. If at most one is new, at least $m+1$ original vertices remain. Otherwise there are $m$ original vertices. Adjoin one further original vertex to those $m$ temporarily. The resulting set contains both triangles. Removing the extra vertex leaves at least one edge of each color. The red edge forms a triangle with $u$ and the blue edge forms one with $v$. This increases odd order by two, as required.
\end{proof}

\section{A cyclic construction}
Theorem~3 of \cite[p.~82]{EG} gives $2k(k-1)<g_2(k)\le (2k-1)^2$ and notes that the upper bound admits a slight improvement. F\"uredi and Ramamurthi \cite[Corollary~4.1]{FR} give $g_2(k)\le v^2$ for every prime power $v>2(k-1)$. Since $v\ge 2k-1$, this never improves on $(2k-1)^2$ for two colors. The following construction saves $4(k-1)$ vertices over $(2k-1)^2$.

\begin{theorem}\label{circle}
For every integer $a\ge1$, put $N=4a^2+1$. On the cycle of length $N$ color a pair red if its cyclic distance is less than $2a$, and blue otherwise. This is a balanced coloring for $a+1$. In particular, $g_2(k)\le4(k-1)^2+1$ for $k\ge2$.
\end{theorem}
\begin{proof}
Fix a set $S$ of $2a^2+1$ positions. For red, cut at an unselected position. Partition the other $4a^2$ consecutive positions into $2a$ blocks of length $2a$. Some block contains at least $a+1$ selected positions, all mutually red.

For blue we want $a+1$ selected positions whose successive cyclic gaps are at least $2a$, including the gap back to the first. Suppose first that some $2a-1$ consecutive positions are unselected. Cut just after them and number the positions from $0$ to $N-1$. Write the selected positions in increasing order as $s_0,\ldots,s_{2a^2}$. Choose
\[
                s_0,s_{2a},s_{4a},\ldots,s_{2a^2}.
\]
Successive ranks differ by $2a$, and the empty interval ensures the last gap.

Otherwise every interval of length $2a-1$ meets $S$. Give one selected position the number $0$ and put $w=4a-2$. In addition to $0$, choose one selected position in each of the $a$ intervals
\[
                [iw-(2a-2),iw],\qquad 1\le i\le a.
\]
The first starts at $2a$ and successive intervals are separated by a difference of $w-(2a-2)=2a$ between endpoints. The last ends at $aw=N-2a-1$. Thus the wraparound gap is sufficient too.
\end{proof}

At $a=2$ the red graph is the third power of the 17-cycle. Every nine vertices contain three in four consecutive positions and three at pairwise cyclic distances at least four. For $k=4$ this bound and the lower bound in \cite{EG} give $25\le g_2(4)\le37$.

\section{The obstruction at order 15}
Call a set \emph{good} if it contains a triangle of each color. Suppose all eight-sets in a coloring of $K_{15}$ are good.

\begin{lemma}\label{core}
After possibly interchanging the colors, there is a red four-clique $Q$. On the eleven remaining vertices $X$ the red graph has maximum degree at most seven and no four-clique, the blue graph has no five-clique, and all eight-sets are good.
\end{lemma}
\begin{proof}
If a vertex has eight neighbors in one color, those neighbors contain a triangle of that color. Together they give a monochromatic four-clique. Otherwise every vertex has degree seven in each color, making the red degree sum odd.

Two disjoint cliques of the same color with orders summing to eight are impossible. A triangle of the opposite color in their union would have two vertices in one clique. This excludes a second red four-clique disjoint from $Q$. It also excludes a five-clique in either color, since eight of the other ten vertices supply a disjoint triangle of that color. Finally a vertex with eight red neighbors in $X$ would give a red four-clique in $X$ by the first argument.
\end{proof}

\section{Extending eleven vertices}
Fix a coloring on $X$ satisfying Lemma~\ref{core}. For $i\in Q$ let $R_i\subseteq X$ be its red neighborhood in $X$. These four rows determine every remaining edge. For $c$ red or blue put $D_i^c=R_i$ or $X\setminus R_i$, respectively.

\begin{lemma}\label{rows}
Take $I\subseteq Q$, $U\subseteq X$ with $|I|+|U|=8$. Suppose $U$ contains no triangle of color $c$. Then $I\cup U$ contains such a triangle if and only if at least one of the following holds.
\begin{enumerate}
\item For some $i\in I$, the set $U\cap D_i^c$ contains an edge of color $c$.
\item The color is red and $U\cap R_i\cap R_j\ne\varnothing$ for some distinct $i,j\in I$.
\item The color is red and $|I|\ge3$.
\end{enumerate}
\end{lemma}
\begin{proof}
Count the vertices of the triangle in $I$. There must be one, two or three. The edges within $I$ are all red, which gives the stated alternatives. Each alternative supplies the required triangle.
\end{proof}

\filbreak
\begin{proposition}[Finite computation]\label{finite}
No coloring on $X$ satisfying Lemma~\ref{core} extends to a balanced triangle coloring on 15 vertices with $Q$ red.
\end{proposition}
\begin{proof}
Appendix~A searches a slightly larger family than Lemma~\ref{core} requires. For $1\le j\le11$, let $\mathcal F_j$ consist of all red--blue colorings on $j$ vertices with no red four-clique and with every eight-set good. Both conditions persist under vertex deletion. We build a table $T_j$ of colorings such that every member of $\mathcal F_j$ is isomorphic to some entry of $T_j$. Only this coverage is needed. Duplicate entries would do no harm.

\smallskip\noindent\emph{Building the tables.}
Start with the one-vertex graph as the sole entry of $T_1$. For each entry of $T_j$ try every one of the $2^j$ red neighborhoods of a new vertex $v$. Retain a trial if it satisfies the following three conditions.
\begin{enumerate}
\item The red degree of $v$ is minimum in the enlarged graph, with ties allowed.
\item The red neighbors of $v$ contain no red triangle.
\item Whenever seven old vertices lack a triangle of one color, the neighbors of $v$ in that color among the seven span an edge of that color.
\end{enumerate}
Replace each retained trial by a canonical key and keep one copy of each key in $T_{j+1}$. A key is the adjacency matrix of a relabeled copy of the trial. Equal keys therefore belong to isomorphic graphs, and discarding a repeated key loses no isomorphism class. A weaker canonical form could only leave duplicates. There are 14,826,200 retained trials in all. The table sizes are
\begin{center}\small
\begin{tabular}{@{}lrrrrrr@{}}\toprule
Order & 1 & 2 & 3 & 4 & 5 & 6 \\\midrule
Entries & 1 & 2 & 4 & 10 & 29 & 120 \\\midrule
Order & 7 & 8 & 9 & 10 & 11 & \\\midrule
Entries & 685 & 6,018 & 74,257 & 939,623 & 6,119,604 & \\\bottomrule
\end{tabular}
\end{center}
To see why this suffices, delete a vertex of minimum red degree from any member of $\mathcal F_{j+1}$. By induction the remainder occurs up to relabeling in $T_j$. Transport the deleted vertex's neighborhood by that relabeling. The first condition holds by choice, the second by the absence of a red four-clique, and the third because adding $v$ to the seven vertices must supply the missing triangle. Thus the trial is retained and its key enters $T_{j+1}$. This proves coverage by induction.

\smallskip\noindent\emph{Checking extensions.}
For each graph in $T_{11}$, number $X$ from $0$ to $10$ and represent a row by the integer $\sum_{x\in R_i}2^x$. Try all $2^{11}$ rows. Keep a row if it passes Lemma~\ref{rows} for every seven-set $U$. For each surviving row $r$, find its compatible partners $s\le r$ by testing all six-sets with those two rows. Equal rows are allowed. In particular, when both rows miss a red edge, a common red neighbor in $U$ can still supply the triangle.

Enumerate nonincreasing triples of pairwise compatible rows and test every five-set for blue. Append each compatible fourth row no larger than the third and apply the five-set test to the other three triples as well. Finally test every four-set for blue with all four rows. Red is automatic for the last two sizes. This tests every possible value of $|I|$. Ordering the rows loses no coloring because any permutation of $Q$ preserves its internal edges. Relabeling a core permutes the row coordinates, and the rows can then be sorted again.
The totals over all entries of $T_{11}$ are
\begin{center}\small
\begin{tabular}{@{}lr@{}}\toprule
Stage & Count\\\midrule
Single rows & 1,217,619,443\\
Compatible pairs, equal rows allowed & 498,639,762\\
Pairwise compatible triples & 214,003,603\\
Triples passing the five-set tests & 2,903,085\\
Quadruples passing all tests with $|I|\le3$ & 314\\
Quadruples passing the four-set tests & 0\\\bottomrule
\end{tabular}
\end{center}
No quadruple survives, which proves the proposition.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Lemmas~\ref{grow} and~\ref{core} would turn a smaller example into an extension excluded by Proposition~\ref{finite}. Theorem~\ref{circle} provides the matching example at 17.
\end{proof}

\smallskip\noindent\textbf{Why the last test matters.}
Number $X$ from $0$ to $10$ and let the red edges in $X$ be
\[
\begin{gathered}
04,\ 05,\ 07,\ 09,\ 0t,\ 15,\ 16,\ 17,\ 18,\ 19,\ 27,\ 28,\ 2t,\\
39,\ 46,\ 47,\ 48,\ 49,\ 58,\ 59,\ 5t,\ 69,\ 6t,\ 7t,\ 8t,
\end{gathered}
\]
where $t$ stands for $10$. Give two vertices of $Q$ the red neighborhood $\{1,2,3,6,8\}$ in $X$ and the other two $\{2,3,4,6,7\}$. This coloring passes every test involving at most three vertices of $Q$. Now take $U=\{0,2,4,7\}$. The red edges of $U$ are $04,07,27,47$, so the only blue edges are $02$ and $24$. Every vertex of $Q$ is joined to $2$ by a red edge. Thus neither blue edge forms a blue triangle with a vertex of $Q$, and no blue triangle can use two vertices of $Q$. Hence $Q\cup U$ contains no blue triangle.

\section{Further checks}
\noindent\textbf{Separate computations.}
The command \texttt{geng -kD7 11} of nauty \cite{MP} lists the 130,426,281 graphs on eleven vertices, up to isomorphism, with no four-clique and maximum degree at most seven. Of these, 6,376,322 have a red triangle in every eight-set, and 6,119,604 have a blue triangle there as well. The degree cutoff loses no member of $\mathcal F_{11}$, since eight red neighbors would give a red four-clique as in Lemma~\ref{core}. Excluding blue five-cliques, as Lemma~\ref{core} allows, removes 22,783 graphs. No such graph admits a compatible pair of rows. Indeed, the six vertices outside a blue five-clique together with the two row vertices would contain a blue triangle. Its union with the five-clique would lack a red triangle, contradicting the row tests. 

Two further programs were run on the remaining 6,096,821 graphs. One uses \texttt{geng}. The other adds vertices of maximum degree and uses its own canonical form. Both give 1,217,265,065 single rows, the last five counts in the table above and the same 314 quadruples up to isomorphism. These form 234 isomorphism classes of graphs on 15 vertices. Direct inspection of all $\binom{15}{8}=6435$ eight-sets finds 35 bad sets in 44 of the 314 colorings and 43 in the other 270. Every bad set contains $Q$ and lacks a blue triangle.

\smallskip\noindent\textbf{Formal verification.}
Lean~4.28.0 with Mathlib v4.28.0 verifies Theorem~\ref{main}, including both searches, as \texttt{Balanced.balanced\_triangle\_number}. The proof uses \texttt{Cert.censusComplete} to establish coverage and \texttt{Balanced.noExtensions} to rule out all extensions. The upper bound uses only the standard axioms. The lower bound uses \texttt{native\_decide} and so also trusts Lean's compiler and native evaluation.

\smallskip\noindent\textbf{Reproduction.}
The companion archive at DOI \href{https://doi.org/10.5281/zenodo.25787808}{10.5281/zenodo.25787808} contains the Lean proofs, certificates and checks. On an AMD EPYC 9V74 the Lean check of 14,826,200 relabelings took 180 seconds. The 72 Lean extension batches took 1,767 seconds and \texttt{independent.cpp} took 736 seconds, each with seven workers.

\medskip
\noindent{\footnotesize\textbf{Use of AI tools.} This paper was prepared with AI assistance as part of a research programme using tools from Orchestration AI, Anthropic, OpenAI and Orly AI. These tools assisted with the development and checking of mathematical arguments, literature search, computational work and drafting text. The author directed the research, provided oversight of the work, made the decisions on its scope and presentation, reviewed the content and takes full responsibility for it.\par}

\newpage
\normalsize
\appendix
\section{The search program}
The program is written in C++17 with GCC built-in functions. It takes no input. Compile it with
\begin{center}
\texttt{g++ -O3 -march=native -std=c++17 balanced.cpp -o balanced}
\end{center}
It prints the table sizes and the counts in Section~4, and exits with status 0 only if no balanced coloring is found. The original run took 21 minutes on one processor.

A graph on $m$ vertices is stored as the lower triangle of its red adjacency matrix. A set of vertices is an integer whose bit $i$ stands for vertex $i$. The function \texttt{grow} builds $T_{m+1}$ from $T_m$. The function \texttt{extend} performs the extension search on one entry of $T_{11}$. For each row it marks the sets in which the row alone supplies no triangle. A blue test on several rows then passes exactly when no set is marked by all of them. Two rows that both miss a red edge in a six-set are tested for a common red neighbor there.

{\scriptsize
\begin{verbatim}
#include <algorithm>
#include <array>
#include <cstdint>
#include <cstdio>
#include <vector>
using namespace std;
using Word = uint64_t;
using Marks = array<Word,8>;          // marks on a list of at most 462 sets
int n, A[2][11];                      // order; red (0) and blue (1) neighborhoods
bool E[2][2048], T[2][2048];          // does the set s contain an edge, a triangle?
int size(int s) { return __builtin_popcount(s); }

// Unpack a graph on m vertices and tabulate edges and triangles of both colors.
void load(Word key, int m) {
  n = m;
  int all = (1<<n)-1;
  for (int v=0; v<n; v++) A[0][v] = 0;
  for (int i=n-1; i>0; i--) for (int j=i-1; j>=0; j--, key>>=1)
    if (key&1) { A[0][i] |= 1<<j; A[0][j] |= 1<<i; }
  for (int v=0; v<n; v++) A[1][v] = all^A[0][v]^(1<<v);
  for (int c=0; c<2; c++) for (int s=1; s<=all; s++) {
    int v = __builtin_ctz(s), r = s&(s-1), t = A[c][v]&r;
    E[c][s] = E[c][r] || t;
    T[c][s] = T[c][r] || E[c][t];
  }
}

// Canonical form: refine the vertex classes, then branch on the first class with
// more than one vertex. The least adjacency matrix over all branches is the key.
Word best;
void canon(const int* B, int m, array<int,11> col, int k) {
  for (int now=0;; k=now+1) {
    int cell[11] = {};
    Word code[11];
    for (int v=0; v<m; v++) cell[col[v]] |= 1<<v;
    for (int v=0; v<m; v++) {
      Word x = col[v];
      for (int c=0; c<k; c++) x = x<<4 | size(B[v]&cell[c]);
      code[v] = x<<4 | v;
    }
    sort(code, code+m);
    now = 0;
    for (int i=0; i<m; i++) {
      if (i && code[i]>>4 != code[i-1]>>4) now++;
      col[code[i]&15] = now;
    }
    if (now+1 == k) break;
  }
  if (k == m) {
    int at[11];
    Word key = 0;
    for (int v=0; v<m; v++) at[col[v]] = v;
    for (int i=1; i<m; i++) for (int j=0; j<i; j++) key = key<<1 | (B[at[i]]>>at[j]&1);
    best = min(best, key);
    return;
  }
  int t = 0;
  while (count(col.begin(), col.begin()+m, t) == 1) t++;
  for (int v=0; v<m; v++) if (col[v] == t) {
    array<int,11> d = col;
    for (int w=0; w<m; w++) if (col[w] > t || (col[w] == t && w != v)) d[w]++;
    canon(B, m, d, k+1);
  }
}

// The table for order m+1 from the table for order m.
vector<Word> grow(const vector<Word>& table, int m, long long& trials) {
  vector<Word> out;
  int all = (1<<m)-1;
  for (Word key : table) {
    load(key, m);
    vector<int> L[2];
    for (int s=0; s<=all; s++) if (size(s) == 7)
      for (int c=0; c<2; c++) if (!T[c][s]) L[c].push_back(s);
    for (int red=0; red<=all; red++) {
      bool ok = !T[0][red];
      for (int v=0; v<m && ok; v++) ok = size(A[0][v])+(red>>v&1) >= size(red);
      for (int s : L[0]) if (!(ok = ok && E[0][s&red])) break;
      for (int s : L[1]) if (!(ok = ok && E[1][s&~red])) break;
      if (!ok) continue;
      int B[11];
      for (int v=0; v<m; v++) B[v] = A[0][v] | (red>>v&1)<<m;
      B[m] = red;
      best = ~Word(0);
      canon(B, m+1, {}, 1);
      out.push_back(best);
    }
  }
  trials += out.size();
  sort(out.begin(), out.end());
  out.erase(unique(out.begin(), out.end()), out.end());
  return out;
}

vector<int> L[2][8];                  // L[c][k]: k-sets of X with no triangle of color c
Marks miss(int c, int k, int nbr) {   // sets in L[c][k] where nbr spans no edge of color c
  Marks m{};
  for (size_t i=0; i<L[c][k].size(); i++) m[i/64] |= Word(!E[c][L[c][k][i]&nbr]) << i%64;
  return m;
}
Marks operator&(Marks a, const Marks& b) { for (int w=0; w<8; w++) a[w] &= b[w]; return a; }
bool any(const Marks& a) { Word x = 0; for (Word w : a) x |= w; return x; }

long long rows, pairs, triples, five, quads, balanced;
bool C[2048][2048];                   // compatible rows

void extend(Word key) {
  load(key, 11);
  for (auto& c : L) for (auto& k : c) k.clear();
  for (int s=0; s<2048; s++) if (int k = size(s); k >= 4 && k <= 7)
    for (int c=0; c<2; c++) if (!T[c][s]) L[c][k].push_back(s);
  vector<int> R;
  for (int r=0; r<2048; r++) {        // tests with one vertex of Q
    bool ok = true;
    for (int s : L[0][7]) if (!(ok = E[0][s&r])) break;
    if (ok) for (int s : L[1][7]) if (!(ok = E[1][s&~r])) break;
    if (ok) R.push_back(r);
  }
  int N = R.size();
  rows += N;
  vector<Marks> red6(N), blue6(N), blue5(N), blue4(N);
  vector<vector<int>> P(N);
  vector<char> used(N);
  for (int i=0; i<N; i++) { red6[i] = miss(0,6,R[i]); blue6[i] = miss(1,6,2047^R[i]); }
  for (int i=0; i<N; i++) for (int j=0; j<=i; j++) {        // two vertices of Q
    bool ok = !any(blue6[i]&blue6[j]);
    if (ok) for (int w=0; w<8; w++)
      for (Word m = red6[i][w]&red6[j][w]; m && ok; m &= m-1)
        ok = L[0][6][64*w+__builtin_ctzll(m)] & R[i] & R[j];
    if ((C[i][j] = ok)) { pairs++; P[i].push_back(j); used[i] = used[j] = 1; }
  }
  for (int i=0; i<N; i++) if (used[i])
    { blue5[i] = miss(1,5,2047^R[i]); blue4[i] = miss(1,4,2047^R[i]); }
  auto three = [&](int i, int j, int k) { return !any(blue5[i]&blue5[j]&blue5[k]); };
  for (int i=0; i<N; i++) for (int j : P[i]) for (int k : P[j]) if (C[i][k]) {
    triples++;
    if (!three(i,j,k)) continue;
    five++;
    for (int l : P[k]) if (C[i][l] && C[j][l] && three(i,j,l) && three(i,k,l) && three(j,k,l)) {
      quads++;
      balanced += !any(blue4[i]&blue4[j]&blue4[k]&blue4[l]);
    }
  }
}

int main() {
  vector<Word> table{0};
  long long trials = 0;
  for (int m=1; m<11; m++) {
    table = grow(table, m, trials);
    printf("order %d: %zu\n", m+1, table.size());
  }
  printf("trials: %lld\n", trials);
  fflush(stdout);
  for (Word key : table) extend(key);
  printf("rows %lld, pairs %lld, triples %lld, after five-sets %lld\n", rows, pairs, triples, five);
  printf("quadruples %lld, balanced %lld\n", quads, balanced);
  return balanced != 0;
}
\end{verbatim}
}
\end{document}